\documentclass[11pt]{amsart}

\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Pp}{\mathbb{P}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\proofstep}[1]{%
    \par\medskip
    \noindent\textbf{#1}\par\nobreak
    \smallskip\noindent\ignorespaces
}

\begin{document}

\title{Counting Cluster and Almost-Cluster Primes}
\author{Neil Dave}

\begin{abstract}
For each nonnegative integer $m$, let $C_m(x)$ count
odd primes $p\leq x$ for which at most $m$ positive
even integers $n\leq p-3$ cannot be represented as
differences of two primes not exceeding $p$.
Thus $C_0(x)$ counts the cluster primes, whose
infinitude remains an open problem of Erd\H{o}s.

Writing $L=\log\log x$, we combine a finite covering
theorem from a recent preprint of Radomskii with
a large sieve estimate to prove
\[
    C_m(x)\ll x\exp(-cL^2\log L)
\]
uniformly for $0\leq m\leq \eta L\log L$ and all
sufficiently large $x$, for some absolute constants
$c,\eta>0$. Taking $m=0$ improves the asymptotic
order of the exponent in Elsholtz's upper bound
for the number of cluster primes.

We also prove that every cluster prime $p>29$
has a twin prime pair in $[p-20,p]$ if
$p\equiv 1\pmod 6$, and a cousin prime pair in
$[p-22,p]$ if $p\equiv 5\pmod 6$.
Both interval lengths are optimal.
Consequently, the infinitude of cluster primes
would imply at least one of the twin prime and
cousin prime conjectures, and hence
\[
    \liminf_{n\to\infty}(p_{n+1}-p_n)\leq 4
\]
where $p_n$ denotes the $n$th prime.
\end{abstract}
\maketitle

\section{Introduction}

Let $\Pp$ denote the set of prime numbers.
An odd prime $p$ is called a \emph{cluster prime}
if every positive even integer $n\leq p-3$ can
be represented as
\[
n=q_1-q_2,\qquad q_1,q_2\in\Pp,\quad q_1,q_2\leq p.
\]
Erd\H{o}s asked whether infinitely many such primes
exist \cite[p.~172, Problem~12]{Er95}, referring to
them as good primes. Blecksmith, Erd\H{o}s, and
Selfridge \cite{BES99} subsequently studied them
under the name cluster primes. The question remains
open and is listed as Problem~17 in the
Erd\H{o}s Problems database \cite{ErdosProblems}.

Let $C(x)$ denote the number of cluster primes
not exceeding $x$.
Blecksmith, Erd\H{o}s, and Selfridge
\cite[Theorem~1]{BES99} proved that
\[
C(x)\ll_A\frac{x}{(\log x)^A}
\]
for every fixed $A>0$.
An intermediate improvement due to Filaseta,
using Hooley's almost pure sieve, is reported
by Elsholtz \cite[p.~281]{El03}:
\[
C(x)\ll x\exp\left(
-a(\log\log x)\log\log\log x
\right)
\]
for some absolute constant $a>0$.
Elsholtz \cite[Section~3, p.~284]{El03}
subsequently established that
\[
C(x)\ll_\gamma x\exp\left(
-\gamma(\log\log x)^2
\right)
\]
for every fixed $0<\gamma<1/8$.

Our first result improves the asymptotic order
of the exponent in Elsholtz's bound, and applies
more generally to primes for which some of the
required differences are missing.

For an odd prime $p$, define
\[
D(p)=\{q_1-q_2:q_1,q_2\in\Pp,\ q_1,q_2\leq p\}
\]
and
\[
M(p)=\#\{n\in2\Z:2\leq n\leq p-3,\ n\notin D(p)\}.
\]
For each nonnegative integer $m$, let
\[
C_m(x)=\#\{p\in\Pp:2<p\leq x,\ M(p)\leq m\}.
\]
We refer to primes satisfying $M(p)\leq m$ as
\emph{almost-cluster primes} with at most $m$
missing differences. In particular, $C(x)=C_0(x)$.

Writing $L=\log\log x$, we prove that there exist
absolute constants $c,\eta>0$ such that
\[
C_m(x)\ll x\exp(-cL^2\log L)
\]
uniformly for all nonnegative integers
$m\leq\eta L\log L$ and all sufficiently large $x$.
Taking $m=0$ gives
\[
C(x)\ll x\exp\bigl(
-c(\log\log x)^2\log\log\log x
\bigr),
\]
improving Elsholtz's upper bound by an additional
factor of order $\log\log\log x$ in the exponent.

The proof builds on Elsholtz's short-interval
prime-pattern counting argument
\cite[Section~2]{El03}.
By converting the almost-cluster condition into
an additive covering condition, we apply
Radomskii's finite covering theorem
\cite[Theorem~1.1]{Rad26} to obtain a stronger
necessary local clustering condition.
Together with the large sieve estimate used by
Elsholtz \cite[Lemma~1]{El03}, this yields the
improved counting bound.

Our second result concerns the connection between
cluster primes and small prime gaps.
Let $p_n$ denote the $n$th prime.
Every cluster prime $p>9$ has another prime in
$[p-6,p)$ \cite[p.~282]{El03}.
Consequently, as noted by Blecksmith, Erd\H{o}s,
and Selfridge \cite[p.~43]{BES99}, the infinitude
of cluster primes would imply
\[
\liminf_{n\to\infty}(p_{n+1}-p_n)\leq6.
\]
For comparison, the Polymath project \cite{Pol14}
established an unconditional upper bound of $246$
for this limit inferior, and an upper bound of $6$
under the generalized Elliott--Halberstam conjecture.

We strengthen the cluster-prime implication by
proving that every cluster prime $p>29$ satisfies
the following conditions:
\begin{itemize}
    \item If $p\equiv1\pmod6$, then $[p-20,p]$
    contains a pair of twin primes.
    \item If $p\equiv5\pmod6$, then $[p-22,p]$
    contains a pair of cousin primes.
\end{itemize}
Both interval lengths are optimal. Consequently,
the infinitude of cluster primes would imply
at least one of the twin prime and cousin prime
conjectures, and hence
\[
\liminf_{n\to\infty}(p_{n+1}-p_n)\leq4.
\]

The counting result is established in Section~2,
and the prime-gap implications in Section~3.

\section{An upper bound for almost-cluster primes}


We first establish our upper bound for the counting
function $C_m(x)$, from which the corresponding bound
for cluster primes follows by taking $m=0$.

\begin{theorem}
\label{thm:counting}
There exist absolute constants $c,\eta,K>0$ such
that, for all sufficiently large $x$, writing
$L=\log\log x$, we have
\[
C_m(x)\leq Kx\exp(-cL^2\log L)
\]
uniformly for all nonnegative integers
$0\leq m\leq\eta L\log L$.
\end{theorem}

\begin{proof}

\proofstep{The additive covering condition.}

Let $p$ be an odd prime with $M(p)\leq m$, and let
$t$ be an integer satisfying $8\leq t\leq p-2$.
Define the set of prime offsets
\[
H=H_p(t)=\{h\in[0,t]\cap\Z:p-h\in\Pp\}.
\]
Thus $|H|=\#(\Pp\cap[p-t,p])$.

For every odd integer $b\in[3,t]$, the integer $p-b$
is positive and even, with $p-b\leq p-3$.
We claim that
\[
p-b\in D(p)
\quad\Longleftrightarrow\quad
b\in\Pp+H.
\]
Indeed, if $p-b=u-v$ for primes $u,v\leq p$,
then $h=p-u=b-v$ satisfies $0\leq h\leq t$
and $p-h=u\in\Pp$. Hence $h\in H$ and $b=v+h$.
Conversely, if $b=q+h$ with $q\in\Pp$ and $h\in H$,
then $p-b=(p-h)-q$, where both primes do not
exceed $p$, since $q\leq b\leq t\leq p-2$.

Since distinct values of $b$ correspond to distinct
required differences $p-b$, the set
\[
U=\{b\in[3,t]\cap\Z:
b\equiv1\pmod2,\ b\notin\Pp+H\}
\]
satisfies $|U|\leq m$.

Define
\[
\widetilde H=H\cup\{b-3:b\in U\}.
\]
Since $3$ is prime, every odd integer in $[3,t]$
belongs to $\Pp+\widetilde H$, and
\[
|\widetilde H|\leq |H|+m.
\]

Now set
\[
B=\widetilde H\cup(\widetilde H+1),
\]
where $\widetilde H+1=\{h+1:h\in\widetilde H\}$.
Every even integer in $[t/2,t]$ has an odd
predecessor in $[3,t]$, since $t\geq8$.
Translating the corresponding representation
by $1$ therefore gives
\[
[t/2,t]\cap\Z\subseteq\Pp+B,
\qquad
|B|\leq2(|H|+m).
\]

We use the following consequence of the contrapositive
of Radomskii's finite covering theorem
\cite[Theorem~1.1]{Rad26}.
There exist absolute constants $a,T_0>0$ such that, for every
$\mathcal B\subseteq\Z_{\geq0}$ and every $T\geq T_0$,
the condition
\[
[T/2,T]\cap\Z\subseteq\Pp+\mathcal B
\]
implies
\[
|\mathcal B\cap[0,T]|+1
>a\log T\log\log T.
\]
Indeed, complete coverage forces the length of
the uncovered block guaranteed by Radomskii's
theorem,
\[
\left\lfloor
\frac{a\log T\log\log T}
     {|\mathcal B\cap[0,T]|+1}
\right\rfloor,
\]
to be zero. The constants are independent of
the choice of $\mathcal B$.

Applying this result to $B$ for $t\geq T_0$ gives
\[
a\log t\log\log t
<|B\cap[0,t]|+1
\leq2(|H|+m)+1.
\]
Consequently,
\begin{equation}
\label{eq:offset-lower-bound}
|H|>\frac a2\log t\log\log t-m-\frac12.
\end{equation}

\proofstep{Choice of interval length.}

The primes $p\leq\sqrt{x}$ contribute at most
$\sqrt{x}$ to $C_m(x)$.
For the remaining primes, put
\[
L=\log\log x,\qquad
t=\lfloor(\log x)^{1/4}\rfloor.
\]
Since $t\to\infty$ and $t=o(\sqrt{x})$, we have
\[
\max\{8,T_0\}\leq t\leq p-2
\]
for every $p\in(\sqrt{x},x]$ and all sufficiently
large $x$.

Our choice of $t$ gives
\[
\log t=\frac L4+o(1),
\qquad
\log\log t=\log L+O(1),
\]
and hence
\[
\log t\log\log t
=\left(\frac14+o(1)\right)L\log L.
\]
Substituting into \eqref{eq:offset-lower-bound},
we obtain
\[
|H|>
\left(\frac a8+o(1)\right)L\log L-m-\frac12.
\]

Choose $\eta=a/32$ and suppose that
$0\leq m\leq\eta L\log L$.
Then
\[
|H|>(3\eta+o(1))L\log L-\frac12.
\]
It follows that, for all sufficiently large $x$,
\begin{equation}
\label{eq:required-clustering}
\#(\Pp\cap[p-t,p])\geq k,
\end{equation}
where
\[
k=\lfloor\eta L\log L\rfloor.
\]
All asymptotic thresholds here are independent
of $p$ and $m$ in the indicated ranges.

\proofstep{Counting prime patterns.}

Let
\[
\mathcal F=\{F\subseteq[0,t]\cap\Z:|F|=k\},
\]
and for each $F\in\mathcal F$ define
\[
A_F=\{n\in(\sqrt{x},x]\cap\Z:
       n-h\in\Pp\text{ for every }h\in F\}.
\]
By \eqref{eq:required-clustering}, every prime
$p\in(\sqrt{x},x]$ counted by $C_m(x)$ belongs
to at least one $A_F$. Hence
\begin{equation}
\label{eq:pattern-union-bound}
C_m(x)\leq\sqrt{x}+\sum_{F\in\mathcal F}|A_F|.
\end{equation}

\proofstep{The sieve estimate.}

We use the following consequence of the large sieve
inequality of Montgomery and Vaughan, as presented
in Elsholtz \cite[Lemma~1, p.~282]{El03}.

Suppose $A\subseteq[1,x]\cap\Z$ avoids
$\omega(\ell)$ residue classes modulo each prime
$\ell$, where $0\leq\omega(\ell)<\ell$.
For a positive integer $s$, put
\[
S=\sum_{\substack{\ell\in\Pp\\
                 \ell\leq x^{1/(2s)}}}
\frac{\omega(\ell)}{\ell}.
\]
If $S>0$, then
\begin{equation}
\label{eq:sieve-inequality}
|A|\leq 2x\left(\frac{s}{S}\right)^s.
\end{equation}

Fix $F\in\mathcal F$.
For every prime $\ell>t$, the offsets in $F$
occupy $k$ distinct residue classes modulo $\ell$,
since their pairwise differences have absolute
value at most $t$.

Moreover, if $\ell<\sqrt{x}-t$ and $n\in A_F$,
then $n-h>\ell$ for every $h\in F$.
Thus $n\equiv h\pmod\ell$ would imply that
$\ell$ divides the prime $n-h>\ell$, a contradiction.
Consequently, $A_F$ avoids at least $k$ residue
classes modulo each prime
\[
t<\ell<\sqrt{x}-t.
\]

Choose
\[
s=\left\lfloor\frac{kL}{4}\right\rfloor,
\qquad y=x^{1/(2s)}.
\]
Since
\[
k\sim\eta L\log L,\qquad
t\sim e^{L/4},\qquad
s\sim\frac{\eta}{4}L^2\log L,
\]
we have $k<t$ for sufficiently large $x$.
Furthermore,
\[
\log y=\frac{e^L}{2s},
\qquad
\log t=\frac L4+o(1),
\]
so $y>t$ eventually. Since $s\geq2$ and
$t\leq x^{1/4}$ for sufficiently large $x$,
\[
y+t\leq2x^{1/4}<\sqrt{x}.
\]
Therefore,
\[
k<t<y<\sqrt{x}-t
\]
for all sufficiently large $x$.

Define
\[
\omega(\ell)=
\begin{cases}
k,&t<\ell\leq y,\\
0,&\text{otherwise}.
\end{cases}
\]
The preceding argument verifies the residue-class
conditions of the sieve inequality, with
$0\leq\omega(\ell)<\ell$ for every prime $\ell$.

By Mertens' second theorem \cite[Theorem~6]{Vil05},
\begin{align*}
S
&=k\sum_{\substack{\ell\in\Pp\\t<\ell\leq y}}
       \frac1\ell\\
&=k\bigl(\log\log y-\log\log t+O(1)\bigr)\\
&=k\bigl(L-\log(2s)-\log L+O(1)\bigr)\\
&=(1+o(1))kL,
\end{align*}
where we used $\log(2s)=O(\log L)$.
In particular, $S>0$ for sufficiently large $x$.

Since $s=(1/4+o(1))kL$, we have $S/s=4+o(1)$.
Applying \eqref{eq:sieve-inequality} therefore gives
\begin{equation}
\label{eq:fixed-pattern-bound}
|A_F|
\leq 2x\exp\left(
-\left(\frac{\log4}{4}+o(1)\right)kL
\right).
\end{equation}
This estimate is uniform over all $F\in\mathcal F$.

\proofstep{Completion of the proof.}

The number of possible patterns satisfies
\[
|\mathcal F|=\binom{t+1}{k}
\leq(t+1)^k
=\exp\left(\left(\frac14+o(1)\right)kL\right),
\]
since $\log(t+1)=L/4+o(1)$.

Combining this estimate with
\eqref{eq:pattern-union-bound} and
\eqref{eq:fixed-pattern-bound}, we obtain
\[
C_m(x)\leq\sqrt{x}
+2x\exp\left(
-\left(\frac{\log4-1}{4}+o(1)\right)kL
\right).
\]

Put $\alpha=(\log4-1)/4>0$.
For sufficiently large $x$, we have
\[
C_m(x)\leq\sqrt{x}
+2x\exp\left(-\frac{\alpha}{2}kL\right).
\]
Since $k=\lfloor\eta L\log L\rfloor
\geq(\eta/2)L\log L$ eventually, it follows that
\[
C_m(x)\leq\sqrt{x}
+2x\exp(-cL^2\log L),
\]
where $c=\alpha\eta/4>0$.

Finally, $L^2\log L=o(\log x)$, so
\[
\sqrt{x}\leq x\exp(-cL^2\log L)
\]
for sufficiently large $x$. Consequently,
\[
C_m(x)\leq3x\exp(-cL^2\log L).
\]
All constants and asymptotic thresholds are
independent of $m$ in the range
$0\leq m\leq\eta L\log L$.
This proves the theorem with $K=3$.
\end{proof}

\begin{corollary}
\label{cor:cluster-count}
There exists an absolute constant $c>0$ such that
the counting function of cluster primes satisfies
\[
C(x)\ll x\exp\bigl(
-c(\log\log x)^2\log\log\log x
\bigr).
\]
\end{corollary}

\begin{proof}
Since $C(x)=C_0(x)$, the result follows by
taking $m=0$ in Theorem~\ref{thm:counting}
and substituting $L=\log\log x$.
\end{proof}

\section{Implications for small prime gaps}

\begin{theorem}
\label{thm:prime-gaps}
Let $p>29$ be a cluster prime.
\begin{enumerate}
    \item If $p\equiv1\pmod6$, then $[p-20,p]$
    contains a pair of twin primes.
    \item If $p\equiv5\pmod6$, then $[p-22,p]$
    contains a pair of cousin primes.
\end{enumerate}
\end{theorem}

\begin{proof}
The integers
\[
p,\quad p-6,\quad p-12,\quad p-18,\quad p-24
\]
occupy all five residue classes modulo $5$.
Since $p-24>5$, one of these integers is composite.
Let $j\in\{1,2,3,4\}$ be the smallest integer
such that $p-6j$ is composite. By minimality,
$p-6i$ is prime for every $0\leq i<j$.

The integer $n=p-(6j+3)$ is positive and even,
with $n\leq p-3$. Since $p$ is a cluster prime,
there exist primes $u,v\leq p$ satisfying
\[
u-v=p-(6j+3).
\]
If $v=3$, then $u=p-6j$, a contradiction.
Moreover, since $u-v$ is positive and even,
both primes are odd. Thus $v\geq5$.

Set $h=p-u$. Then
\[
h=6j+3-v,\qquad 0\leq h\leq6j-2.
\]
Since $v\equiv1$ or $5\pmod6$, we have
$h\equiv2$ or $4\pmod6$. Consequently,
\[
h=6i+d,\qquad 0\leq i<j,\quad d\in\{2,4\}.
\]

By construction, $q=p-6i$ is prime, and
\[
u=p-h=q-d.
\]
Hence $(u,q)$ is a pair of primes differing
by either $2$ or $4$.

Since $i<j\leq4$, we have $q\geq p-18$
and $u\geq p-22>3$. Also, $q\equiv p\pmod6$.

If $p\equiv1\pmod6$, then $d=4$ would imply
$u=q-4\equiv3\pmod6$, contradicting the
primality of $u$. Thus $d=2$, and the twin
prime pair $(u,q)$ lies in $[p-20,p]$.

Similarly, if $p\equiv5\pmod6$, then $d=2$
would imply $u\equiv3\pmod6$. Hence $d=4$,
and the cousin prime pair $(u,q)$ lies in
$[p-22,p]$.
\end{proof}

\begin{corollary}
If there are infinitely many cluster primes, then
there are infinitely many twin prime pairs or
infinitely many cousin prime pairs. In particular,
\[
\liminf_{n\to\infty}(p_{n+1}-p_n)\leq4,
\]
where $p_n$ denotes the $n$th prime.
\end{corollary}

\begin{proof}
At least one of the residue classes $1$ and $5$
modulo $6$ must contain infinitely many cluster
primes. Theorem~\ref{thm:prime-gaps} therefore
gives infinitely many twin or cousin prime pairs,
respectively.

These pairs cannot belong to a finite collection,
since each lies within a bounded distance of its
associated cluster prime. Each pair contains a
consecutive prime gap of at most $4$, yielding
the asserted bound.
\end{proof}

\begin{remark}
The interval lengths $20$ and $22$ in
Theorem~\ref{thm:prime-gaps} are sharp.

For the cluster prime $p=5119$, the primes in
$[5099,5119]$ are
\[
5099,\quad5101,\quad5107,\quad5113,\quad5119.
\]
The only twin prime pair is $(5099,5101)$.

For the cluster prime $p=12659$, the primes in
$[12637,12659]$ are
\[
12637,\quad12641,\quad12647,\quad12653,\quad12659.
\]
The only cousin prime pair is $(12637,12641)$.

Exact enumeration of the prime differences gives
$M(5119)=M(12659)=0$, confirming that both are
cluster primes. Since each unique pair contains
the lower endpoint of its respective interval,
neither interval length can be reduced while
retaining the theorem for all cluster primes $p>29$.
\end{remark}

\section*{AI Disclosure}

Generative AI tools, including ChatGPT (OpenAI), were
used in developing proof strategies and candidate
mathematical arguments, assisting with literature
searches, generating and checking computations, and
drafting and revising the manuscript.

The author reconstructed and reviewed the proofs,
including the applications of the cited external
results, and takes responsibility for the mathematical
claims and final text.


\end{document}